\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black,
  pdftitle={Algebraic independence of Hecke-Mahler series and their derivatives at positive algebraic points},
  pdfauthor={Elias De Jesus},
  pdfsubject={Transcendence; algebraic independence; Hecke-Mahler series; Subspace Theorem},
  pdfkeywords={Hecke-Mahler series, algebraic independence, Euler derivatives, residue classes,
    Subspace Theorem, continued fractions, curve periods}]{hyperref}
\usepackage{url}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{inputthm}{Subspace Theorem}
\newtheorem*{relthm}{Relative Subspace Theorem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\F}{\mathcal F}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bX}{\mathbf X}\newcommand{\bY}{\mathbf Y}\newcommand{\bP}{\mathbf P}
\newcommand{\bQ}{\mathbf Q}\newcommand{\bV}{\mathbf V}\newcommand{\bA}{\mathbf A}
\newcommand{\bT}{\mathbf T}\newcommand{\bU}{\mathbf U}\newcommand{\bC}{\mathbf C}
\newcommand{\bg}{\mathbf g}
\newcommand{\vin}{v_*}

\begin{document}

\title[Hecke--Mahler series at positive points]
      {Algebraic independence of Hecke--Mahler series\\and their derivatives at positive algebraic points}
\author{Elias De Jes\'us}
\address{Independent Researcher}
\email{dejesuselias10@gmail.com}
\urladdr{https://orcid.org/0009-0007-0190-9143}
\date{15 December 2026}


\begin{abstract}
For irrational $\theta\in(0,1)$ let $H_\theta(z)=\sum_{j\ge0}\floor{j\theta}z^j$ and let
$G_s$ collect the terms whose index lies in a fixed class $s$ modulo $e$. We prove that
for distinct pairs $(z_i,s_i)$, with $z_i$ real algebraic in $(0,1)$, the values of all
Euler derivatives $(D^rG_{s_i})(z_i)$, $D=z\,d/dz$, are algebraically independent over
the algebraic numbers, provided the continued fraction denominators of $\theta$ satisfy
$\log q_{k+1}=o(q_k)$; the assertion for derivatives is made under that condition
throughout. For values alone no growth hypothesis is needed. The proof uses
only the classical Subspace Theorem and never evaluates $H_\theta$ at a negative or
nonreal point. Splitting by residue classes yields the values and first derivatives at
$\pm x$ from data at the single positive point $x$, and a rank formula for all rational
dilations $\{a\theta\}$. Using the Subspace Theorem with coefficients in the field of
curve periods, we deduce that $\log2/\log3$, $H_\gamma(2/3)$, $H_\gamma(-2/3)$,
$H_\gamma'(2/3)$ and $H_\gamma'(-2/3)$ are algebraically independent over $\Qb$, where
$\gamma=\log2/\log3$; this last statement uses the relative input. For quadratic $\theta$
the results over the algebraic numbers follow from work of Tanuma by Fourier inversion and
the dilation reduction.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\theta$ be irrational with $0<\theta<1$ and let
\[
 H_\theta(z)=\sum_{j\ge0}\floor{j\theta}z^j ,\qquad |z|<1,
\]
be the Hecke--Mahler series. Mahler proved that $H_\theta(\alpha)$ is transcendental for
algebraic $\alpha$ with $0<|\alpha|<1$ when $\theta$ is a quadratic irrational, and the work
of Loxton and van der Poorten removed the hypothesis on $\theta$ for this ordinary linear
floor series \cite[and its reference~{[9]}]{lvdp}. Algebraic independence of
several values is more delicate, and the known statements split according to the
continued fraction of $\theta$; they are reviewed at the end of this section.

This paper asks a question that does not mention several points at all. Fix one positive
algebraic $x\in(0,1)$ and an integer $e\ge1$, and separate the coefficients of
$H_\theta$ by the residue of their index:
\begin{equation}\label{eq:Gs}
 G_s(z)=\sum_{\substack{j\ge0\\ j\equiv s\ (\mathrm{mod}\ e)}}\floor{j\theta}z^j ,
 \qquad s\in\Z/e\Z .
\end{equation}
Are the numbers $G_0(x),\dots,G_{e-1}(x)$ of \eqref{eq:Gs} algebraically independent? Their
sum is $H_\theta(x)$, so the question is whether the single floor sequence $\floor{j\theta}$
carries $e$ independent pieces of information when read along arithmetic progressions.
Theorem~\ref{thm:main} says that it does, together with all Euler derivatives
\[
            D=z\frac{d}{dz},\qquad D^rG_s .
\]

Two features of this formulation drive everything. First, multiplying by $1-z^{en}$
preserves every residue class, because $en\equiv0$ modulo $e$; this lets a shift by a
continued fraction denominator $n$ act on each class separately. Second, the whole
argument stays at positive real arguments. No value of $H_\theta$ at a negative or
nonreal point is ever used, and the multiplicative weight
$L(w)=-\log\bg^{w}$ attached to the points is injective on integer vectors precisely
because the points are positive. This is what makes the proof short.

\subsection*{The five numbers at $\pm2/3$}
Before stating the general theorem we record the example that motivated it. Let
\[
 \gamma=\frac{\log2}{\log3},\qquad x=\frac23 ,
\]
and take $e=2$, so that $G_0$ and $G_1$ collect the even and odd indices. Then
\begin{equation}\label{eq:evenodd}
 H_\gamma(x)=G_0(x)+G_1(x),\qquad H_\gamma(-x)=G_0(x)-G_1(x),
\end{equation}
and, since $H_\theta'(z)=(DH_\theta)(z)/z$ and $D$ is invariant under $z\mapsto-z$,
\begin{equation}\label{eq:evenoddder}
 H_\gamma'(x)=\frac{(DG_0)(x)+(DG_1)(x)}{x},\qquad
 H_\gamma'(-x)=\frac{(DG_1)(x)-(DG_0)(x)}{x}.
\end{equation}
The sign in the second formula is the only subtlety: differentiating
$H(-z)=G_0(z)-G_1(z)$ gives $-H'(-z)=G_0'(z)-G_1'(z)$. The two blocks
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ and
$x^{-1}\left(\begin{smallmatrix}1&1\\-1&1\end{smallmatrix}\right)$ have determinants
$-2$ and $2x^{-2}$, so \eqref{eq:evenodd}--\eqref{eq:evenoddder} are an invertible linear
change of variables over $\Qb$. Consequently the four numbers
$H_\gamma(\pm x)$, $H_\gamma'(\pm x)$ are algebraically independent over $\Qb$ exactly
when the four numbers $G_0(x),G_1(x),(DG_0)(x),(DG_1)(x)$ are, and the latter live at the
single positive point $x$.

Adjoining $\gamma$ itself is a genuinely different matter, discussed in
Section~\ref{sec:gamma}: it requires independence over a field containing $\gamma$,
which we obtain from a Subspace Theorem with coefficients in the field of curve periods.

\subsection*{Results}
Write $\theta=[0;a_1,a_2,\dots]$ with convergent denominators $q_k$, and consider the
growth condition
\begin{equation}\label{eq:A}
                 \log q_{k+1}=o(q_k). \tag{A}
\end{equation}
Every $\theta$ of finite irrationality measure satisfies \eqref{eq:A}; by
Lemma~\ref{lem:Atransfer} the condition is equivalent to
$\log(1/\norm{j\theta})=o(j)$, where $\norm{\cdot}$ is the distance to the nearest
integer.

\begin{theorem}\label{thm:main}
Let $\theta\in(0,1)$ be irrational and satisfy \eqref{eq:A}, and let $e\ge1$. Let
$(z_1,s_1),\dots,(z_S,s_S)$ be distinct pairs with $z_i$ real algebraic, $0<z_i<1$, and
$s_i\in\Z/e\Z$, and let $h_i\ge0$ be integers. Then the numbers
\[
            (D^rG_{s_i})(z_i),\qquad 1\le i\le S,\quad 0\le r\le h_i ,
\]
are algebraically independent over $\Qb$.
\end{theorem}

\begin{theorem}\label{thm:values}
If all $h_i=0$, the conclusion of Theorem~\ref{thm:main} holds for \emph{every} irrational
$\theta\in(0,1)$, with no growth hypothesis.
\end{theorem}

Condition \eqref{eq:A} is used at exactly one place in the proof, in
Lemma~\ref{lem:unbounded}, to compare a later shift with the first surviving one; the
comparison involves a factor $N^{H-r}$ with $H=\max_ih_i$, which is absent when $H=0$.
We make this explicit in Remark~\ref{rem:whereA}.

The residue decomposition converts into a statement about rational dilations of the
slope. For $a\in\Q_{>0}$ write $\{a\theta\}$ for the fractional part and put
$R(x)=x/(1-x)^2$.

\begin{theorem}\label{thm:dilations}
Let $\theta\in(0,1)$ be irrational and satisfy \eqref{eq:A}. Let a finite set of triples
$(a,x,r)$ be given, with $a\in\Q_{>0}$, $x$ real algebraic in $(0,1)$ and $r\ge0$ an
integer, the triples distinct. Then the numbers $(D^rH_{\{a\theta\}})(x)$ are
algebraically independent over $\Qb$. The same holds for every irrational $\theta$ if all
$r=0$.
\end{theorem}

The proof of Theorem~\ref{thm:dilations} is an exact linear algebra reduction, stated as
Proposition~\ref{prop:rank}, which also exhibits every relation when one allows
intermediate data. Finally:

\begin{theorem}\label{thm:gamma}
Let $\gamma=\log2/\log3$ and $x=2/3$. Assume the Relative Subspace Theorem of
Section~\ref{sec:input}. Then
\[
 \gamma,\qquad H_\gamma(x),\qquad H_\gamma(-x),\qquad
 H_\gamma'(x),\qquad H_\gamma'(-x)
\]
are algebraically independent over $\Qb$.
\end{theorem}

Theorems~\ref{thm:main}, \ref{thm:values} and~\ref{thm:dilations} use only the classical
Subspace Theorem over a number field. Theorem~\ref{thm:gamma} is the only statement in
this paper that uses the relative input; see Section~\ref{sec:gamma}.

\subsection*{What is new, and what is not}\label{sec:prior}
For \emph{quadratic} $\theta$ Tanuma's Corollary~1.2.1 states that for a real quadratic
irrational $\omega$ the infinite set
$\{h_\omega^{(l)}(\alpha): l\ge0,\ \alpha\in\Qb,\ 0<|\alpha|<1\}$ is algebraically
independent \cite[Cor.~1.2.1]{tanuma}, \cite{tanumaJNT}. Applying Fourier inversion to
the $e$ rotations $\zeta^{t}x$, where $\zeta$ is a primitive $e$-th root of unity,
immediately yields the residue statement \eqref{eq:Gs} over $\Qb$ for quadratic $\theta$,
and the same device at the slope $\theta/L$ yields the rational dilation statement. Thus for
quadratic $\theta$ the conclusions of Theorems~\ref{thm:main}--\ref{thm:dilations} over
$\Qb$ are consequences of Tanuma's theorem, and we claim no novelty in that range.
Theorem~\ref{thm:gamma} is a separate statement, proved under the relative input.
The content of this paper is that the conclusions persist for non-quadratic $\theta$,
under \eqref{eq:A} for derivatives and unconditionally for values, by an argument that
never leaves the positive real axis.

The even--odd identity itself is classical. Adamczewski and Faverjon record, for a
positive real $\omega$ and before any reduction of the slope modulo one,
\begin{equation}\label{eq:AF}
 f_\omega(z)+f_\omega(-z)-2f_{2\omega}(z^2)=0 ,
\end{equation}
in the notation $f_\omega=H_\omega$ \cite[Rem.~1.4]{af2}. In our normalisation
$\floor{2m\theta}=m\floor{2\theta}+\floor{m\{2\theta\}}$, so \eqref{eq:AF} reads
$H_\theta(z)+H_\theta(-z)-2H_{\{2\theta\}}(z^2)=2\floor{2\theta}R(z^2)$, which for
$\theta=\gamma$ and $z=2/3$ is the relation $72/25$ recorded in
Example~\ref{ex:rank2}. We use \eqref{eq:AF} only to explain which relations exist; it
is not an input to any proof.

The results we cite for non-quadratic $\theta$ concern values rather than derivatives.
Flicker proves that the values $H_\theta(\alpha_1),\dots,H_\theta(\alpha_m)$ are
algebraically independent under the assumption that the numbers
$\log|\alpha_1|,\dots,\log|\alpha_m|$ are linearly independent over
$\Q+\lambda\Q$ for a real number $\lambda=\lambda(\theta)$, specified in his Section~5 as
$\liminf_jq_{j+1}/q_j$ when the partial quotients are bounded
\cite[Thm.~1 and \S5]{flicker}. Nishioka treats unbounded partial quotients, assuming that
no ratio $\alpha_i/\alpha_j$ is a root of unity \cite{nishioka}. Masser settles the
quadratic case completely \cite{masser}. These are statements about individual tuples of
values, and the joint claim made here is of a different kind; it is nevertheless worth
recording why the Fourier comparison of \eqref{eq:Gs} does not simply reduce to these two
results when $e\ge2$. For such $e$ that comparison expresses the $G_s(x)$ through the values
$H_\theta(\zeta^{t}x)$, where $\zeta$ is a primitive $e$-th root of unity, and those points
share a single modulus with all ratios roots of unity. The hypothesis of Flicker therefore
fails, because the log-moduli coincide, and the hypothesis of Nishioka fails, because the
quotients are roots of unity.

\section{The shift identity and the residue projection}\label{sec:shift}

Throughout, $\theta=[0;a_1,a_2,\dots]$ has convergents $p_k/q_k$. Fix $k$ and write
\[
 n=q_k,\quad m=q_{k-1},\quad p=p_k,\quad p'=p_{k-1},\quad N=q_{k+1},
\]
\[
 \delta=n\theta-p,\quad \sigma=\operatorname{sgn}\delta,\quad
 \lambda_k=-\frac{m\theta-p'}{\delta}=[a_{k+1};a_{k+2},\dots]>1 .
\]

\begin{lemma}\label{lem:shift}
For $j>0$ the quantity $\floor{(j+n)\theta}-\floor{j\theta}-p$ equals $\sigma$ exactly at
the indices
\[
 j_b=n\floor{b\lambda_k}+bm=bN+n\floor{b\{\lambda_k\}},\qquad b\ge1,
\]
and vanishes at every other $j>0$. At $j=0$ it equals $e_0$, where $e_0=-1$ if $\delta<0$
and $e_0=0$ otherwise. Consecutive indices satisfy $j_{b+1}-j_b\ge N$.
\end{lemma}

\begin{proof}
Write $\varepsilon_j=\floor{j\theta+n\theta}-\floor{j\theta}-p
=\floor{j\theta+\delta}-\floor{j\theta}$, since $n\theta=p+\delta$ and $p\in\Z$. As
$|\delta|<1$, $\varepsilon_j\in\{0,\sigma\}$, and $\varepsilon_j\ne0$ exactly when some
integer $l$ satisfies $-1<(j\theta-l)/\delta<0$; both endpoints are excluded because
$\theta$ is irrational. Since $|np'-mp|=1$ the pair $(n,p),(m,p')$ is a basis of $\Z^2$,
so write $(j,l)=a(n,p)+b(m,p')$ with $a,b\in\Z$. Then
\[
 j\theta-l=a(n\theta-p)+b(m\theta-p')=\delta\,(a-b\lambda_k),
\]
so the condition becomes $-1<a-b\lambda_k<0$. For $b=0$ this is impossible. For $b\ne0$
it forces $a=\floor{b\lambda_k}$, because $b\lambda_k\notin\Z$. If $b<0$ then
$a\le b\lambda_k<0$ and $bm<0$, so $j=an+bm<0$. Conversely every $b\ge1$ yields
$a-b\lambda_k=-\{b\lambda_k\}\in(-1,0)$. This gives $j=j_b$ as stated, and the second
expression follows from $\floor{b\lambda_k}=b\floor{\lambda_k}+\floor{b\{\lambda_k\}}$
and $N=\floor{\lambda_k}n+m$. Finally
$j_{b+1}-j_b=N+n(\floor{(b+1)\{\lambda_k\}}-\floor{b\{\lambda_k\}})\ge N$. At $j=0$ the
value is $\floor{\delta}$, which is $-1$ for $\delta<0$ and $0$ otherwise.
\end{proof}

Splitting $H_\theta$ at the index $n$ and using Lemma~\ref{lem:shift},
\begin{equation}\label{eq:base}
 (1-z^n)H_\theta(z)=P(z)+Q(z),\qquad
 P(z)=\sum_{j<n}\floor{j\theta}z^j+\frac{pz^n}{1-z}+e_0z^n,\quad
 Q(z)=\sigma\sum_{b\ge1}z^{\,n+j_b}.
\end{equation}

Let $\Pi_s$ be the projection retaining the coefficients of exponents $\equiv s$ modulo
$e$.

\begin{lemma}\label{lem:project}
With $P_s=\Pi_s\bigl(P\sum_{h=0}^{e-1}z^{hn}\bigr)$ one has
\begin{equation}\label{eq:proj}
 (1-z^{en})G_s=P_s+Q_s,\qquad
 Q_s=\sigma\sum_{\substack{b\ge1,\ 1\le t\le e\\ j_b+nt\equiv s\ (\mathrm{mod}\ e)}}
      z^{\,j_b+nt}.
\end{equation}
No hypothesis relating $n$ and $e$ is used.
\end{lemma}

\begin{proof}
Multiplying \eqref{eq:base} by $\sum_{h=0}^{e-1}z^{hn}$ and telescoping gives
$(1-z^{en})H_\theta=(P+Q)\sum_{h<e}z^{hn}$. Because $en\equiv0$ modulo $e$, multiplication
by $1-z^{en}$ maps each residue class to itself, so $\Pi_s$ commutes with it and
$\Pi_s[(1-z^{en})H_\theta]=(1-z^{en})G_s$. Finally
$Q\sum_{h<e}z^{hn}=\sigma\sum_{b\ge1}\sum_{t=1}^{e}z^{j_b+nt}$ with $t=h+1$, and applying
$\Pi_s$ retains the stated terms.
\end{proof}

The only property of $n$ used is $en\equiv0\pmod e$; in particular $n$ need not be
invertible modulo $e$, and $\gcd(n,e)>1$ is allowed throughout.

Fix the points $z_1,\dots,z_S$ and put $X_i=z_i^{\,n}$. Let $\bV$ denote the tuple of the
numbers $(D^rG_{s_i})(z_i)$ and $\bP,\bQ$ the corresponding tuples obtained from $P_{s_i}$
and $Q_{s_i}$.

\begin{lemma}\label{lem:matrix}
With $M$ block diagonal, the blocks being lower triangular of size $h_i+1$,
\begin{equation}\label{eq:M}
 M\bV=\bP+\bQ,\qquad
 M_{i;r,t}=\mathbf 1_{r=t}-X_i^{\,e}\binom rt (en)^{\,r-t}\quad(0\le t\le r\le h_i).
\end{equation}
The diagonal entries are $1-X_i^e$, so $\det M=\prod_i(1-X_i^e)^{h_i+1}$. As $n\to\infty$
one has $M\to I$ and $M^{-1}$ is bounded. Moreover the entries of $M^{-1}\bQ$ are the
Euler derivatives of $Q_{s_i}/(1-z^{en})$, which amounts to extending the range
$1\le t\le e$ in \eqref{eq:proj} to all $t\ge1$.
\end{lemma}

\begin{proof}
Applying $D^r$ to $(1-z^{en})G_s$ and using $D^{j}(1-z^{en})=-(en)^jz^{en}$ for $j\ge1$,
\[
 D^r\bigl[(1-z^{en})G_s\bigr]
 =D^rG_s-z^{en}\sum_{t\le r}\binom rt (en)^{r-t}D^tG_s ,
\]
which is \eqref{eq:M} after evaluation at $z_i$. Since $X_i^e=z_i^{en}$ decays
geometrically while $(en)^{r-t}$ grows polynomially, every off-diagonal entry tends to
$0$ and the diagonal tends to $1$. The last assertion follows by applying the same
identity to $(1-z^{en})\cdot Q_s/(1-z^{en})$, and $1/(1-z^{en})=\sum_{u\ge0}z^{enu}$ shifts
$t$ by multiples of $e$, which preserves the residue of $j_b+nt$ modulo $e$.
\end{proof}

\section{Arithmetic input}\label{sec:input}

Let $K\subset\C$ be a number field containing the points $z_i$ and $\sqrt{-1}$. For the
statements over $\Qb$ we also require $K$ to contain all coefficients of the polynomial
relation fixed in Section~\ref{sec:relation}, chosen before any cutoff below. Let $S$ be a
finite set of places of $K$ containing all infinite places, large enough that every $z_i$
is an $S$-unit and every $(1-z_i^e)^{-1}$ is an $S$-integer. Let $\vin$ be the place given
by the fixed embedding $K\subset\C$. Absolute values extend the usual ones and carry local
weights $d_v=[K_v:\Q_v]/[K:\Q]$ over the corresponding completion of the base field. With
maximum norms put
\[
 H_S(\mathbf x)=\prod_{v\in S}\norm{\mathbf x}_v^{d_v},\quad
 H(\mathbf x)=\prod_{v}\norm{\mathbf x}_v^{d_v},\quad
 \Pi_S(\mathbf x)=\prod_{v\in S}\prod_{j=1}^{a}|L_{j,v}(\mathbf x)|_v^{d_v},
\]
and write $h(y)=\log H(1,y)$.

\begin{inputthm}
Let $a\ge2$ and for each $v\in S$ let $L_{1,v},\dots,L_{a,v}$ be linearly independent linear
forms in $a$ variables with coefficients in $K$. For every fixed
$\epsilon>0$ the nonzero $\mathbf x\in K^a$ with
\[
             \Pi_S(\mathbf x)/H_S(\mathbf x)^a<H(\mathbf x)^{-a-\epsilon}
\]
lie in finitely many proper $K$-linear subspaces of $K^a$.
\end{inputthm}

This is the projective form of the Subspace Theorem of Schmidt and Schlickewei, in the
shape stated by Evertse, Gy\H{o}ry, Stewart and Tijdeman \cite[\S4, (4.1), p.~122]{egst};
see \cite[Ch.~7]{bg} for a textbook account. The projective dimension is $a-1$. This is the
precise case used for Theorems~\ref{thm:main}--\ref{thm:dilations}: the forms have
coefficients in $K$, which is legitimate because $K$ was chosen to contain the finitely many
algebraic coefficients of the relation before any cutoff was fixed. The returned subspaces,
and hence the returned linear relations, have coefficients in $K$. The relative input of the
next paragraph is kept separate and is used only in Section~\ref{sec:gamma}.

Let $\F\subset\C$ denote the \emph{field of curve periods}: the subfield generated over
$\Qb$ by all iterated integrals $\int_\pi\omega_1\cdots\omega_r$ of algebraic one-forms
$\omega_1,\dots,\omega_r$ along piecewise $C^1$ paths $\pi$ with algebraic endpoints on
smooth affine curves defined over $\Qb$. We use the relative theorem only in the special
case needed here.

\begin{relthm}
The conclusion above holds with $E=\F$, provided that at each infinite place $v$ the forms
are taken with respect to a fixed embedding $\sigma_v\colon K\to\C$ inducing $v$, that
coefficients from $\F$ occur only at the distinguished infinite place $\vin$, and that at
every other place of $S$, with its fixed embedding into an algebraic closure of the
corresponding completion, the forms are coordinate forms.
\end{relthm}

The relative statement is the content of the declaration \verb|projective_subspace| in
OpenAI's formalisation at the pinned revision \cite{oai}; the formal verification recorded
by Sutherland \cite{sutherland} concerns that external declaration, and nothing else. We
use the relative theorem only in Section~\ref{sec:gamma}. None of the deductions in this
paper has been formalised, and no external record bears on them.

\begin{lemma}\label{lem:heights}
The entries of $\bP$ lie in $K$, are $S$-integral, and satisfy $h(P_{i,r})\le A_0n$ for a
constant $A_0$ depending only on the data fixed above. 
\end{lemma}

\begin{proof}
Projection leaves the finite part a polynomial of degree $O_e(n)$ with integer
coefficients of polynomial size. For the rational part $pz^n/(1-z)$ the projection selects
one geometric progression per shift, starting at an exponent $O_e(n)$ and with denominator
dividing $1-z^e$; the Euler derivatives raise that denominator to a bounded power. Applying
the local bounds $\max(1,|z_i|_v)^{O_e(n)}$ termwise, with an extra polynomial factor at
the infinite places for the number and size of the coefficients, gives the estimate.
\end{proof}

Finally, let $\bg=(g_1,\dots,g_l)$ be a basis of the multiplicative group generated by
$z_1,\dots,z_S$ modulo torsion; since the $z_i$ are positive there is no torsion. Write
$z_i=\bg^{v_i}$ with $v_i\in\Z^l$ and
\[
  L(w)=-\log \bg^{w},\qquad w\in\Z^l .
\]
Then $L(v_i)>0$ for every $i$, and $L$ is injective on $\Z^l$ because the generators are
positive and multiplicatively independent. Injectivity of $L$ is used repeatedly and is
the one place where positivity of the points is essential. Enlarging $S$, we take the
generators to be $S$-units.

\section{Isolating one slot}\label{sec:isolate}

Group the points by the primitive ray carrying their exponent vectors: on a fixed ray
write $v_i=k_iw$ with $w$ primitive and $k_i>0$. Two points on the same ray with the same
$k_i$ coincide, so pairs $(z_i,s_i)$ on a ray with equal $k_i$ differ only in the residue.

\begin{lemma}\label{lem:isolate}
Fix a ray, a nonempty subset $T$ of the pairs on it, and let $k=\min_{i\in T}k_i$ and $s$
be the residue of a chosen pair with $k_i=k$. Let $n,b_0$ be coprime positive integers,
put $U=nP+b_0J$, and complete $(n,b_0)$ to a unimodular change of coordinates
$(P,J)\mapsto(U,W)$. Put $M_0=e\cdot\operatorname{lcm}_{i\in T}k_i$. Then the congruences
\[
                   U\equiv ks,\qquad W\equiv k \pmod{M_0}
\]
are solvable, they can be met with $P$ arbitrarily large relative to $J$, and any
$(P,J)$ satisfying them has the property that among the pairs of $T$ exactly the chosen
one satisfies $k_i\mid P$, $k_i\mid J$ and $U/k_i\equiv s_i$ modulo $e$.
\end{lemma}

\begin{proof}
A unimodular change of coordinates maps the sublattice $k_i\Z^2$ onto itself, so
$k_i\mid P$ and $k_i\mid J$ hold if and only if $k_i\mid U$ and $k_i\mid W$. Each $k_i$
divides $M_0$, so $W\equiv k$ modulo $M_0$ forces $k_i\mid k$; minimality of $k$ then
gives $k_i=k$. Since $k\mid\operatorname{lcm}_ik_i$ we have $e\mid M_0/k$, and
$U\equiv ks$ modulo $M_0$ yields $U/k\equiv s$ modulo $e$. Among the pairs with $k_i=k$
the point is the same and only the residue varies, so exactly one pair survives.
Solvability and the freedom to translate $P$ and $J$ independently by multiples of $M_0$
follow because the coordinate change is invertible modulo $M_0$.
\end{proof}

\section{A polynomial relation and the unbounded case}\label{sec:relation}

Suppose the numbers of Theorem~\ref{thm:main} are algebraically dependent over
$E\in\{\Qb,\F\}$. List them in any order refining the derivative order at each pair, take
the first dependent initial segment and relabel it $\bV$. Then all earlier entries are
algebraically independent, so the kernel of evaluation at $\bV$ in $E[\bT]$ is a height
one prime ideal of a unique factorisation domain, hence principal: it is generated by an
irreducible $f$. Normalise one coefficient of total degree $d=\deg f$, indexed by $\nu$,
to $1$. Every polynomial over $E$ of degree at most $d$ vanishing at $\bV$ is then a
scalar multiple of $f$; in particular no nonzero polynomial over $E$ of smaller degree
vanishes at $\bV$. Some lower orders may be absent from $f$; we retain them as variables,
which keeps the differentiation formulas triangular. In the classical case we assume, as
in Section~\ref{sec:input}, that $K$ contains the coefficients of $f$.

\begin{lemma}\label{lem:unbounded}
Theorem~\ref{thm:main} holds along any subsequence of centres with $N/n\to\infty$.
\end{lemma}

\begin{proof}
Put $\bA=M^{-1}\bP$. By Lemmas~\ref{lem:matrix} and~\ref{lem:heights}, together with the
standard inequalities for heights of sums, products and inverses, its entries have height
$O(n)$. Writing
$d_b=\floor{b\{\lambda_k\}}$ and $S_{b,t}=bN+n(d_b+t)$, Lemmas~\ref{lem:project}
and~\ref{lem:matrix} give
\begin{equation}\label{eq:err}
 V_{i,r}-A_{i,r}
 =\sigma\!\!\sum_{\substack{b,t\ge1\\ S_{b,t}\equiv s_i\ (\mathrm{mod}\ e)}}\!\!
    S_{b,t}^{\,r}z_i^{\,S_{b,t}}=O\bigl(N^{H}\rho^{N}\bigr),
 \qquad H=\max_ih_i,\ \rho=\max_iz_i,
\end{equation}
because $j_1=N$ and $bN\le j_b\le b(N+n)$.

Apply the Subspace Theorem to the vector of all monomials in $\bA$ of total degree at
most $d$, including the constant monomial $1$, selecting only the infinite places and
replacing the coordinate row indexed $\nu$ at $\vin$ by $f$. Since the vector contains $1$,
its local maximum is at least one at every place, so each unchanged factor of the
normalised product is at most one and
$\Pi_S/H_S^a\le|f(\bA)|^{d_{\vin}}$. By \eqref{eq:err} and $f(\bV)=0$ this is at most
$e^{-c_1N}$ for some $c_1>0$, while $\log H=O(n)$; as $N/n\to\infty$ the hypothesis of the
theorem holds for any fixed small $\epsilon>0$. We do not assume that $\bA$ is $S$-integral.
Hence a fixed nonzero $K$-polynomial of degree at most $d$ vanishes at $\bA$ for infinitely
many centres, and therefore at $\bV$ by continuity. By minimality it is proportional to
$f$, so $f\in K[\bT]$ and $f(\bA)=0$ along the subsequence.

Group \eqref{eq:err} by the ray $w$, by $J=k_ib$, $P=k_i(d_b+t)$ and by $r$. On a ray the
contribution is $\sigma\beta_w^{\,JN+nP}(JN+nP)^rc_{w,J,P,r}$ with
$\beta_w=\bg^{w}$ and $(c_{w,J,P,r})_{i,r}=k_i^{-r}$ at the slots with $k_i\mid P,J$,
$P/k_i>d_{J/k_i}$ and $(nP+NJ)/k_i\equiv s_i$ modulo $e$, and $0$ at all other slots; in
particular the entry is $0$ when the order $r$ exceeds $h_i$. Call a direction $c$
inactive when $c\cdot\nabla f\equiv0$. The inactive vectors form a linear subspace, and
translation by any of them leaves $f$ unchanged, because the derivative of
$t\mapsto f(\bT+tc)$ vanishes identically. The series converge absolutely, so the sum of
all inactive contributions is a single translation of this kind and may be deleted exactly,
before any Taylor expansion.

Some direction is active, and the minimal active cost is bounded independently of the
centre. Fix a primitive ray $w$ and an order $r$ for which
\[
 T=\{i: v_i=k_iw,\ h_i\ge r,\ \partial_{i,r}f\not\equiv0\}
\]
is nonempty, and apply Lemma~\ref{lem:isolate} to this $T$ with $b_0=N$, which is coprime to
$n$. Choose representatives $1\le J\le M_0$ and $J<P\le J+M_0$. Since $d_b<b$ the floor
cutoff $P/k_i>d_{J/k_i}$ is automatic for these representatives. Exactly one index of $T$
contributes, and every other contributing slot at that order on the ray has identically zero
partial derivative. Thus $c_{w,J,P,r}\cdot\nabla f=k_i^{-r}\partial_{i,r}f\not\equiv0$ for
the chosen $i$. For each of the
finitely many resulting pairs $(w,J)$, membership of a slot for $P>J$ is periodic in $P$
with period $e\operatorname{lcm}_ik_i$, so the first active $P$ is bounded as well.

Now minimise the cost $JL(w)$ over retained directions. The candidate costs form a finite
union of positive arithmetic progressions $L(w)\Z_{>0}$, so the minimum $c$ exists, only
finitely many $J$ occur at that cost, and injectivity of $L$ determines a unique pair
$(w,J)$. Stabilise on one subsequence the residues, the finitely many relevant floors, the
minimising pair $(w,J)$, the first active $P$ and the highest active order $r$ there. Put
$S_*=JN+nP$ and divide by $\beta_w^{S_*}S_*^{\,r}$. Three estimates are kept separate. The
lower orders at the same $P$ cost $O(1/N)$. The later $P$ at the same $J$ cost
$O(N^{H-r}\beta_w^{\,n})$, which is $o(1)$ by \eqref{eq:A}. The higher costs are
$O(N^He^{-(c+\eta)N})$ before division, where $\eta>0$ is the next cost gap, and after
division they are
\[
 O\!\left(N^{H-r}\exp\bigl(-\eta N+nPL(w)\bigr)\right)=o(1),
\]
because $P$ is fixed and $n=o(N)$. The retained increment is $O(\beta_w^{S_*}S_*^{\,r})$, so
its quadratic Taylor remainder is negligible as well. Therefore
\[
 0=f(\bV)-f(\bA)=\sigma\beta_w^{S_*}S_*^{\,r}\bigl(c_{w,J,P,r}\cdot\nabla f(\bV)+o(1)\bigr),
\]
and the pairing is nonzero because $c\cdot\nabla f$ is a nonzero polynomial of degree less
than $d$. This contradiction proves the lemma.
\end{proof}

\begin{remark}\label{rem:whereA}
Condition \eqref{eq:A} is used only in the comparison
$N^{H-r}\beta_w^{\,n}=o(1)$. When $H=0$ one has $r=0$ and the factor $\beta_w^{\,n}$ tends
to $0$ unconditionally, so no growth hypothesis is required. This is the sole difference
between Theorems~\ref{thm:main} and~\ref{thm:values} in the unbounded case; the bounded
case below assumes bounded digits and never invokes \eqref{eq:A}.
\end{remark}

\section{Bounded digits: coordinates and a finite list}\label{sec:bounded}

Assume now $a_k\le A_*$ for all $k$, so $\lambda_k<A_*+1$. Use Laurent variables
$\bX,\bY$ and set $X_i=\bX^{v_i}$, $Y_i=\bY^{v_i}$, $W_a=\bX^{a'}\bY^{a''}$ for
$a=(a',a'')\in\Z^{2l}$, with the numerical specialisation $(\bX,\bY)=(\bg^{n},\bg^{m})$.
A \emph{label} records the sign $\sigma$, the residues of $(n,m)$ modulo $e$, and the
finitely many retained floors; for a fixed truncation there are finitely many labels.
Introduce formal parameters $u,v$ for $n,m$, replace $n$ by $u$ in $M$, and truncate $\bQ$
after $b=J$:
\[
 Q^{[J]}_{i,r}=\sigma\sum_{b=1}^{J}\ \sum_{\substack{1\le t\le e\\
   n(\floor{b\lambda_k}+t)+mb\equiv s_i\ (\mathrm{mod}\ e)}}
   \bigl(u(\floor{b\lambda_k}+t)+vb\bigr)^{r}X_i^{\floor{b\lambda_k}+t}Y_i^{b}.
\]
With $\Delta=\prod_i(1-X_i^e)^{h_i+1}$ put $F_k=\Delta^{d}f\bigl(M^{-1}(\bP+Q^{[J]})\bigr)$.
At the numerical values $|F_k|\ll_Jn^{H}\rho^{(J+1)n}$ by \eqref{eq:M} and summation of the
geometric tail with polynomial weights. In the expansion the degree in $\bP$ is at most
$d$, and the degree in $(u,v)$ is at most $b_0=dH$: indeed in a block the $(r,t)$ entry of
$\Delta M^{-1}$ is homogeneous of degree $r-t$ in $u$ by triangular inversion, and
multiplying by the order $t$ component gives parameter degree at most $r\le H$.

Let $\mathcal I$ index the monomials of degree at most $d$ in $\bP$, and $\mathcal B$ the
monomials of degree at most $b_0$ in $(u,v)$. Choose the first cutoff $J$ using the full
list $\mathcal B$:
\begin{equation}\label{eq:J}
 (J+1)d_{\vin}\log(1/\rho)>2|\mathcal B|A_0\sum_{t\in\mathcal I}|t|_1 .
\end{equation}
Let $A$ bound the maximum norm of the $W$-indices occurring in $F_k$, and choose a box
$\norm{a}_\infty\le B$ in $\Z^{2l}$ whose cardinality $N_B$ at most doubles when the box
is enlarged by $A$.

For a fixed label on a given infinite set of centres, choose a basis $\mathcal B'\subseteq
\mathcal B$ of the $K$-span of the restrictions of the polynomial functions of $(n,m)$ to
that set, with $1\in\mathcal B'$, and expand $F_k$ in that basis. Use the coordinates
$W_a\,b(n,m)\,\bP^{t}$ for $a$ in the enlarged box, $b\in\mathcal B'$ and $t\in\mathcal I$,
and at $\vin$ replace each row indexed $(a,1,\nu)$ with $a$ in the inner box by $W_aF_k$.
The coefficient of $\bP^{\nu}$ in $F_k$ at zero $\bX$, that is in the constant term before
the Laurent substitution, equals $1$, since there $M=I$ and $Q^{[J]}=0$; every other
contribution carries a nonconstant monomial in the $X_i$ and so strictly increases
$L(a')$. Ordering rows by $L(a')$ therefore makes the changed minor triangular with unit
diagonal, and the forms are linearly independent.

The coordinate vector contains $1$ and is $S$-integral, so its local maximum outside $S$ is
one and $H_S=H$. At the changed rows we bound the remaining $\bP^{\nu}$ factors by positive
local logarithms rather than dividing by a coordinate, which avoids any vanishing
denominator. Every monomial $W_a$ cancels in the product over all places, including in the
changed rows, by the product formula and the $S$-unit property of the generators. The
factors $b(n,m)$ contribute $O(\log n)$ each to the logarithmic height. Using
Lemma~\ref{lem:heights} we obtain, whenever the product is nonzero,
\[
 \log\Pi_S\le nN_B\Bigl(2|\mathcal B|A_0\sum_{t\in\mathcal I}|t|_1
  -(J+1)d_{\vin}\log(1/\rho)\Bigr)+O(\log n),
\]
which is negative and linear in $n$ by \eqref{eq:J}, while $\log H=O(n)$. Fixing the
dimension first and then choosing $\epsilon>0$ small, the Subspace Theorem applies. There
are finitely many labels and finitely many exceptional subspaces, and selecting one nonzero
$K$-linear equation for each gives finitely many polynomials
\begin{equation}\label{eq:R}
 R(u,v,\bX,\bY,\bP)=\sum_{a,t}W_a\,p_{a,t}(u,v)\,\bP^{t},
 \qquad p_{a,t}\in\operatorname{span}_K\mathcal B',\quad |t|_1\le d,
\end{equation}
such that at every sufficiently large centre at least one of them evaluates to zero.

If an assigned $R$ becomes identically zero in $(\bX,\bY,\bP)$ after the substitution
$u=n$, $v=m$, then all its coefficient functions vanish at that centre. Restrict attention
to the subset of centres where this happens. By independence of $\mathcal B'$ at least one
coefficient is a nonzero function on the parent set, so the dimension of the restricted
span drops strictly. Repeat the construction on each such infinite subset; the bound
\eqref{eq:J} used the full $\mathcal B$ and therefore remains valid. The branching is
finite and terminates. After discarding finitely many centres, every remaining centre
carries an assigned relation from one fixed finite list for which $R(n,m,\cdot)$ is a
nonzero polynomial.

\section{Bounded digits: no formal identity}\label{sec:formal}

Fix an irrational $\lambda>1$, a sign, and coprime positive integers $u=n$, $v=m$ with the
prescribed residues, such that $R(n,m,\cdot)\ne0$. Let $\bQ^{\infty}$ be the series above
with all $b\ge1$ and $\lambda$ in place of $\lambda_k$, and $\bC=M^{-1}\bQ^{\infty}$, so
that
\[
 C_{i,r}=\sigma\!\!\sum_{\substack{b,t\ge1\\ n(\floor{b\lambda}+t)+mb\equiv s_i\
 (\mathrm{mod}\ e)}}\!\!
 \bigl(n(\floor{b\lambda}+t)+mb\bigr)^{r}X_i^{\floor{b\lambda}+t}Y_i^{b}.
\]
We work in the ring of Laurent series with finitely many terms below each bound for the
weight $L(a')+\tau L(a'')$, $\tau>0$; the weights of $X_i$ and $Y_i$ are positive, so all
products and geometric expansions are legitimate, and refining the weight by a lexicographic
order shows the ring is a domain.

\begin{lemma}\label{lem:formal}
$R\bigl(n,m,\bX,\bY,M(\bV-\bC)\bigr)$ is a nonzero formal series.
\end{lemma}

\begin{proof}
Suppose it vanishes. Replacing $\bV$ by an indeterminate $\bT$, every Laurent coefficient
is a polynomial over $K$ of degree at most $d$ vanishing at $\bV$, hence a scalar multiple
of $f$ by Section~\ref{sec:relation}; so the series equals $Bf(\bT)$ for a series $B$. It
is nonzero because the affine substitution $\bT\mapsto M(\bT-\bC)$ is invertible over the
field of fractions and $R\ne0$. The coefficient of $\bT^{\nu}$ receives contributions only
from top-degree terms, where the translation does not act, so $B$ is a nonzero Laurent
\emph{polynomial}; this includes the case $d=1$.

Substitute $\bT=\bU+\bC$. The left side becomes $R(n,m,\bX,\bY,M\bU)$, a finite Laurent
polynomial. On the right the part of degree $d-1$ in $\bU$ is
$B\bigl(f_{d-1}(\bU)+\nabla f_d(\bU)\cdot\bC\bigr)$. Choose a monomial of $\nabla f_d$ whose
coefficient vector $c$ is nonzero; then $B\sum_{i,r}c_{i,r}C_{i,r}$ is finite. Put
$D_0=\prod_i(1-X_i^e)^{h_i+1}$ and $L_0=D_0\sum c_{i,r}C_{i,r}$. For each $b$ the
coefficient of $X_i^{\floor{b\lambda}+t}$ is a polynomial in $t$ of degree at most $h_i$ on
each class modulo $e$, so multiplication by $(1-X_i^e)^{h_i+1}$, an $(h_i+1)$-fold finite
difference of step $e$, annihilates all but the first $e(h_i+1)$ shifts. Hence the support
of $L_0$ satisfies $\norm{a'-\lambda a''}_\infty\le C_0$ for some $C_0$; the finitely many
outer shifts only change $C_0$.

We claim $L_0$ is finite. Choose $w$ so that the functional $a\mapsto w\cdot(a'-\lambda a'')$
separates the finite support of $B$, which is possible by irrationality of $\lambda$; it is
bounded on the strip. If $B$ is a monomial the claim is immediate. Otherwise let its
maximal term have gap $\eta>0$ to the others, and suppose $L_0$ had infinite support. Let
$U$ be the infimum over finite deletions of the suprema of the functional on that support.
Infinitely many terms exceed $U-\eta/3$; cancelling the product of such a term with the
maximal term of $B$ requires another term of $L_0$ above $U+2\eta/3$, of which there are
only finitely many, and each can cancel only finitely many products. Hence $BL_0$ would have
infinite support, contradicting its finiteness.

Since $D_0$ involves only $\bX$ it acts injectively on each $\bY$-slice, so
$\sum c_{i,r}C_{i,r}$ has only finitely many $\bY$-indices. Choose a ray meeting the support
of $c$, write $v_i=k_iw$, and set $C_i(y)=\sum_rc_{i,r}y^{r}$. For every sufficiently large
$J$ and every $P>\lambda J$ the coefficient at $(Pw,Jw)$ gives, with $U=nP+mJ$,
\[
 \sum_{\substack{i\ \text{on the ray},\ k_i\mid P,\ k_i\mid J\\ U/k_i\equiv s_i\
 (\mathrm{mod}\ e)}} C_i(U/k_i)=0 ,
\]
since $b=J/k_i$ and $t=P/k_i-\floor{b\lambda}>0$ exactly on these slots. Apply
Lemma~\ref{lem:isolate} with $b_0=m$, which is coprime to $n$, to the smallest $k_i$ on the
ray with $C_i\ne0$ and one of its residues; take $J$ large in the resulting class and then
infinitely many $P>\lambda J$ in its class. Only the selected polynomial contributes, at
infinitely many distinct arguments, so it vanishes identically, contradicting the choice of
$c$.
\end{proof}

\section{Bounded digits: limiting weights and the contradiction}\label{sec:limits}

Consider the two-sided digit strings obtained as limits about centres tending to infinity,
with $a_k$ at position zero. This set is nonempty and compact and is invariant under both
shifts; choose a minimal nonempty compact invariant subset $\Omega$. For $x\in\Omega$ put
$\tau=[0;x_0,x_{-1},\dots]$ and $\lambda=[x_1;x_2,\dots]$; both are irrational, and for
centres matching ever longer central blocks of $x$ one has $m/n\to\tau$ and
$\lambda_k\to\lambda$.

\begin{lemma}\label{lem:tau}
One may choose $x\in\Omega$ so that
\begin{equation}\label{eq:5}
  L(a')+\tau L(a'')=0\ \Longrightarrow\ L(a')=L(a'')=0 .
\end{equation}
Consequently distinct exponent pairs have distinct weights, with no uniform gap required.
\end{lemma}

\begin{proof}
If $\Omega$ is infinite, the set of pasts is uncountable. Otherwise it is countable, and
$\Omega$ is covered by countably many closed fibres of the past map; by Baire one of them
has interior, and by minimality a dense orbit visits that interior twice, giving two times
with the same past and hence a periodic left tail. Shifting far into that tail produces a
periodic point of $\Omega$, so $\Omega$ is finite, a contradiction. Hence the pasts are
uncountable, while the relations \eqref{eq:5} forbid only countably many values
$\tau=-L(a')/L(a'')$; choose $\tau$ transcendental over the countable field generated by
$K$, the entries of $\bV$ and the numbers $L(e_1),\dots,L(e_l)$.

If $\Omega$ is finite then $x$ is periodic and $\tau$ is a quadratic irrational. A failure
of \eqref{eq:5} with $L(a'')\ne0$ gives $|\bg^{a''}|^{\tau}=|\bg^{a'}|^{-1}$, an algebraic
number, contradicting the Gelfond--Schneider theorem since $|\bg^{a''}|$ is algebraic,
positive and different from $1$. Hence $L(a'')=0$ and then $L(a')=0$. In both cases
injectivity of $L$ turns \eqref{eq:5} into distinctness of weights.
\end{proof}

Fix such an $x$. For each $R$ and label substitute $M\bV-\bQ^{\infty}$ at the limiting
$\lambda$, keeping $u,v$ free and the residues fixed in the indicators; the coefficients are
polynomials over $K(\bV)$ of degree at most $D_1$, where one may take $D_1=2dH$. Order the
Laurent indices by weight and retain an index whenever its coefficient increases the complex
span of its predecessors; only finitely many are retained. By Lemma~\ref{lem:formal} the
first nonzero specialised coefficient exists at each actual coprime centre, and it must be
retained, since otherwise it would lie in the span of its predecessors and vanish with them.

Only after this list is fixed do we choose the second truncation $b\le J_1\ge J$. With
$C_R$ bounding $|L(a')|+|L(a'')|$ over the outer shifts and $W_*$ the largest retained
weight, require
\[
 J_1\log(1/\rho)-C_R>W_*+2 .
\]
The span argument above locates the first nonzero coefficient; it does not assert that the
later nonretained coefficients vanish, so the comparison must be made over the whole finite
truncation. For every relation and label, expand the substitution with $b\le J_1$ at the
limiting tail, keeping the polynomial parameters free and collecting equal Laurent
monomials, and let $\mathcal A$ be the finite union of all resulting supports together with
the retained indices. Any term containing an omitted index has limiting weight greater than
$W_*+2$, so truncation leaves unchanged every coefficient of weight at most $W_*$, and the
omitted part contributes $O(n^{C}e^{C_Rn}\rho^{J_1n})$ numerically. By \eqref{eq:5} distinct
indices in $\mathcal A$ have distinct limiting weights. A sufficiently long central word
fixes every floor through $J_1$, keeps the retained weights within one unit of their limits,
and preserves the order and at least half of every positive gap on $\mathcal A$ when $m/n$
replaces $\tau$; if there is only one index the gap requirement is empty.

At an actual centre the first surviving coefficient belongs to the retained list, all
earlier coefficients vanishing upon specialisation. Divide \eqref{eq:R} by the corresponding
monomial. Each later term of the finite expansion is then bounded by a fixed polynomial in
$n$ times $e^{-\delta_0n}$ for some $\delta_0>0$ independent of the centre, by the gaps just
fixed, and the divided omitted tail is $O(n^{C}e^{-n})$ by the choice of $J_1$. No lower
bound on the first nonzero coefficient is used. Absorbing the polynomial factors and
reducing the exponent, we obtain one of finitely many polynomials $p$ with
\begin{equation}\label{eq:6}
            0<|p(n,m)|\le e^{-\delta n},\qquad \delta>0 .
\end{equation}
We emphasise the strict left inequality: $p$ is nonzero \emph{at the evaluated centre}.

\begin{lemma}\label{lem:infinite}
If $\Omega$ is infinite, \eqref{eq:6} is impossible.
\end{lemma}

\begin{proof}
Pass to centres approaching the chosen limit and to a fixed $p$. Its highest homogeneous
part evaluated at $(1,\tau)$ is nonzero because $\tau$ was chosen transcendental over the
field containing the coefficients of $p$. Dividing $p(n,m)$ by $n^{\deg p}$ gives a nonzero
limit, contradicting \eqref{eq:6}.
\end{proof}

\begin{lemma}\label{lem:periodic}
If $\Omega$ is finite, \eqref{eq:6} is impossible.
\end{lemma}

\begin{proof}
Let $P$ be the period. At centres separated by $2P$ steps inside a matching periodic block
the column $q=(n,m)^{\mathsf T}$ advances by one fixed matrix $A$, a product of $2P$ digit
matrices $\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$. Thus $A$ has positive
integer entries, determinant $1$ and trace greater than $2$, with eigenvalues
$\mu>1$ and $\mu^{-1}$ conjugate quadratic irrationals. Taking $2P$ rather than $P$ steps is
a uniform way to obtain determinant $1$; for the all-ones word a single digit step reverses
the sign of $n^2-nm-m^2$.

Let $\alpha$ be a left eigenform for $\mu$ with coefficients in the ring of integers of
$\Q(\mu)$ and let $\beta$ be its quadratic conjugate. The norm $I(q)=\alpha(q)\beta(q)$ is a rational integer, and it is nonzero for
$q\ne0$ because a rational vector in the kernel of $\alpha$ would also lie in the kernel of
$\beta$. Hence $|I(q)|\ge1$, and since $|\alpha(q)|,|\beta(q)|=O(n)$ for $0<m\le n$, both are
$\gg n^{-1}$.

If the finite list has $s_0$ members, choose $1+2D_1s_0$ centres spaced by $2P$ inside one
finite block containing all required neighbourhoods; that block recurs arbitrarily late. In
each copy some $p$ occurs at least $2D_1+1$ times; pass to a subsequence with that $p$ and
those offsets fixed, so the pairs are $A^{j}q$ at distinct fixed $j$. Expanding $p$ in the
coordinates $\alpha,\beta$ and grouping monomials by the difference of exponents gives fixed
polynomials $P_\bullet$ with
\[
 p(A^{j}q)=\sum_{\iota=-D_1}^{D_1}\mu^{\iota j}
   \alpha(q)^{\iota_+}\beta(q)^{\iota_-}P_\iota\bigl(I(q)\bigr),
 \qquad \iota_\pm=\max(\pm\iota,0),
\]
since $\alpha(A^jq)=\mu^j\alpha(q)$, $\beta(A^jq)=\mu^{-j}\beta(q)$ and $I$ is invariant. The
matrix $(\mu^{\iota j})$ is invertible by Vandermonde after row scaling, because $\mu>1$
makes the $\mu^{j}$ distinct. By \eqref{eq:6} at the selected offsets every grouped
coefficient is exponentially small in $n$. At least one is nonzero, because the values
$p(A^jq)$ are nonzero by the strict left inequality in \eqref{eq:6}. A fixed nonzero
polynomial has its nonzero values at rational integers bounded away from $0$, by growth at
infinity and finiteness of its zero set, so that coefficient is $\gg n^{-D_1}$. This
contradicts exponential smallness.
\end{proof}

\begin{remark}\label{rem:conic}
The last proof never requires polynomial evaluation to be injective on the orbit. This
matters: for the all-ones word $I(q)=n^2-nm-m^2$ takes the value $-1$ on one parity class of
Fibonacci pairs and $+1$ on the other, so a polynomial such as $I-1$ vanishes identically
along a parity class. What the argument uses is only that the selected $p$ is nonzero at the
centres actually evaluated, which is exactly the strict inequality in \eqref{eq:6}.
\end{remark}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:values}]
If the digits are unbounded, choose a subsequence with $N/n\to\infty$ and apply
Lemma~\ref{lem:unbounded}. If they are bounded, Sections~\ref{sec:bounded},
\ref{sec:formal} and~\ref{sec:limits} produce \eqref{eq:6}, which
Lemmas~\ref{lem:infinite} and~\ref{lem:periodic} exclude. The two cases are exhaustive. For
Theorem~\ref{thm:values} note that \eqref{eq:A} was used only in
Lemma~\ref{lem:unbounded} through the factor $N^{H-r}$, which is absent when $H=0$; see
Remark~\ref{rem:whereA}.
\end{proof}

\section{Rational dilations}\label{sec:dilations}

\begin{lemma}\label{lem:Atransfer}
Condition \eqref{eq:A} is equivalent to $\log(1/\norm{j\theta})=o(j)$, and it passes to
$\theta/L$ for every positive integer $L$.
\end{lemma}

\begin{proof}
For $q_k\le j<q_{k+1}$ best approximation gives $\norm{j\theta}\ge\norm{q_k\theta}$ and
$(2q_{k+1})^{-1}<\norm{q_k\theta}<q_{k+1}^{-1}$. Hence
$\log(1/\norm{j\theta})\le\log(2q_{k+1})$ with $j\ge q_k$, so \eqref{eq:A} implies
$\log(1/\norm{j\theta})=o(j)$; taking $j=q_k$ gives the converse. If $c$ is the integer
nearest to $j\theta/L$ then $|j\theta-Lc|=L\norm{j\theta/L}$, so
$\norm{j\theta}\le L\norm{j\theta/L}$ and $\log(1/\norm{j\theta/L})\le\log L+
\log(1/\norm{j\theta})=o(j)$.
\end{proof}

Fix a finite selection of distinct triples $(a,x,r)$ and an integer $L\ge1$ clearing all
denominators of the multipliers $a$. Put $m=aL\in\Z_{>0}$, $\rho=x^{1/m}$ taken positive,
and let $e=\operatorname{lcm}$ of the occurring $m$. Apply the theorems at the single slope
$\alpha=\theta/L$, which is irrational and inherits \eqref{eq:A} by
Lemma~\ref{lem:Atransfer}.

\begin{proposition}\label{prop:rank}
With $R(x)=x/(1-x)^2$ one has
\begin{equation}\label{eq:7}
 (D^{r}H_{\{a\theta\}})(x)+\floor{a\theta}(D^{r}R)(x)
   =m^{-r}\!\!\sum_{\substack{0\le s<e\\ m\mid s}}\!\!(D^{r}G_s)(\rho),
\end{equation}
the $G_s$ being formed with the slope $\alpha$ and modulus $e$. Grouping the rows of the
selection by the pair $(\rho,r)$, the rows are linearly independent over $\Q$.
\end{proposition}

\begin{proof}
Because $m\mid e$, the condition $m\mid(j\bmod e)$ is equivalent to $m\mid j$, so the
residue classes indicated partition the multiples of $m$ and
$\sum_{m\mid s}G_s(\rho)=\sum_{k\ge0}\floor{mk\alpha}\rho^{mk}
=\sum_{k\ge0}\floor{ka\theta}x^{k}$, using $m\alpha=a\theta$ and $\rho^m=x$. Now
$\floor{ka\theta}=k\floor{a\theta}+\floor{k\{a\theta\}}$ gives the case $r=0$. For general
$r$ the Euler weight at $j=mk$ is $(mk)^{r}=m^{r}k^{r}$, which produces the factor
$m^{-r}$.

For independence, fix $(\rho,r)$. Within that group the value of $m$ determines
$x=\rho^{m}$ and hence the row, so distinct rows have distinct $m$. The row for $m$ is
supported on the columns $s$ with $m\mid s$. Given a nontrivial relation, let $m$ be the
smallest index with nonzero coefficient and consider the column $s\equiv m$. A row $m'$
contains it only if $m'\mid m$; minimality forces $m'=m$, so only one row contributes and
its coefficient vanishes, a contradiction. If the smallest such $m$ equals $e$ then every
$m'$ with nonzero coefficient divides $e$ and is at least $e$, hence equals $e$, and the
relation has a single term, which is again impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dilations}]
The columns on the right of \eqref{eq:7} are indexed by triples $(\rho,s,r)$. Group the
columns with equal $(\rho,s)$, include every order through the maximum occurring in that
group, and apply Theorem~\ref{thm:main} once at the slope $\alpha$ to the resulting distinct
pairs; the numbers so obtained are algebraically independent over $\Qb$, and we then pass to
the required subset. If every $r$ equals $0$ use Theorem~\ref{thm:values} instead, which
needs no growth hypothesis, so that Lemma~\ref{lem:Atransfer} is not required. By Proposition~\ref{prop:rank} the rows are
independent, so completing them to an invertible linear change of the column variables shows
that the left sides of \eqref{eq:7} are algebraically independent; subtracting the algebraic
offsets $\floor{a\theta}(D^rR)(x)$ changes nothing.
\end{proof}

\begin{remark}\label{rem:rank}
Proposition~\ref{prop:rank} computes more than independence, for the rows of \eqref{eq:7}.
Take any finite collection of such rows, repetitions allowed, and let $B$ be the matrix on
the distinct column variables $(D^rG_s)(\rho)$, the rows being scaled by $m^{-r}$. Writing
the selected values as $Y=BX-c$, where $c$ is the vector of algebraic offsets in
\eqref{eq:7}, their transcendence degree over $\Qb$ is $\operatorname{rank}B$, and the ideal
of polynomial relations among them is generated by the affine linear equations
$\ell^{\mathsf T}(Y+c)=0$ for a basis $\ell$ of $\ker B^{\mathsf T}$. Indeed a row basis
extends to an invertible linear transformation of the independent column variables, and
eliminating the remaining rows by these equations leaves independent coordinates.
\end{remark}

\begin{remark}\label{rem:ordinary}
Theorems~\ref{thm:main} and~\ref{thm:dilations} are stated for Euler derivatives. To pass to
ordinary derivatives one must first adjoin every lower order at each point and then take the
desired subset, because the change of basis is triangular with diagonal $z_i^{r}$. The
caution is not vacuous. Take $\theta=\gamma$, $x=2/3$, $z=x^2$ and $G=H_{\{2\gamma\}}$.
Applying $D_x^2$ to \eqref{eq:AF} with the reduced slope gives the Euler relation
\[
 (D^2H_\gamma)(x)+(D^2H_\gamma)(-x)=8(D^2G)(z)+8(D^2R)(z),
\]
whereas differentiating twice in the ordinary sense gives
\[
 H_\gamma''(x)+H_\gamma''(-x)-8zG''(z)-4G'(z)=8zR''(z)+4R'(z)=\tfrac{135108}{625},
\]
an identity involving the lower order $G'$. That identity alone does not exclude a further
relation among the three second ordinary derivatives, so we argue directly. By
Theorem~\ref{thm:main} with $e=2$ at the single point $x$, and the triangular change of
derivative basis, the numbers $G_0''(x)$, $G_1''(x)$, $G_0'(x)$ are algebraically
independent over $\Qb$. Since $G_0(x)=G(z)+R(z)$,
\[
 H_\gamma''(\pm x)=G_0''(x)\pm G_1''(x),\qquad
 G''(z)=\frac{G_0''(x)-G_0'(x)/x}{4z}-R''(z),
\]
which is an invertible affine transformation over $\Qb$. Hence $H_\gamma''(x)$,
$H_\gamma''(-x)$ and $G''(z)$ are algebraically independent.
\end{remark}

\begin{example}\label{ex:rank2}
At $\theta=\gamma$ and $x=2/3$, with $\{2\gamma\}=2\gamma-1$ and $\floor{2\gamma}=1$,
\eqref{eq:AF} reads
\[
 H_\gamma(2/3)+H_\gamma(-2/3)-2H_{2\gamma-1}(4/9)=2R(4/9)=\tfrac{72}{25}.
\]
The rank and the pairwise assertions are seen directly in the basis $(G_0(x),G_1(x))$, which
is algebraically independent by Theorem~\ref{thm:main}. Adding $R(x^2)$ to the third entry
turns it into $G_0(x)$, and the three rows become
\[
 (1,1),\qquad (1,-1),\qquad (1,0).
\]
Each two-row minor is $-2$, $-1$ or $1$, hence nonzero. So the three values have
transcendence degree $2$ while any two of them are algebraically independent, and the signed
row is what makes the third entry independent of either one of the others.
\end{example}

\section{The slope as an extra coordinate}\label{sec:gamma}

\begin{proof}[Proof of Theorem~\ref{thm:gamma}]
Let $\gamma=\log2/\log3$. It is irrational by unique factorisation, since $2^{q}=3^{p}$ has
no solution in positive integers. It is not algebraic: an algebraic irrational $\gamma$ would
make $3^{\gamma}=2$ transcendental by the Gelfond--Schneider theorem. By Bugeaud's effective
irrationality measure for quotients of logarithms of rational numbers \cite[Thm.~1.1]{bugeaud}
the number $\gamma$ has finite irrationality measure, hence satisfies \eqref{eq:A} by
Lemma~\ref{lem:Atransfer}; no numerical value of any partial quotient is needed. Finally
$\gamma\in\F$: integrating $dt/t$ from $1$ to $2$ and from $1$ to $3$ on the multiplicative
group exhibits $\log 2$ and $\log3$ as curve periods, and $\F$ is a field.

Run the proof of Theorem~\ref{thm:main} with $E=\F$ and the Relative Subspace Theorem in
place of the classical one, at the slope $\gamma$, modulus $e=2$, the single point $x=2/3$,
both residues and $h_i=1$. Only the forms at $\vin$ carry coefficients outside $K$; all
other rows are coordinate forms with algebraic coefficients, as required. We conclude that
$G_0(x),G_1(x),(DG_0)(x),(DG_1)(x)$ are algebraically independent over $\F$, hence over
$\Qb(\gamma)\subseteq\F$.

Suppose now that $\Phi$ is a nonzero polynomial over $\Qb$ in five variables vanishing at
$\gamma,H_\gamma(x),H_\gamma(-x),H_\gamma'(x),H_\gamma'(-x)$. Write
$\Phi=\sum_{\iota}T_0^{\iota}\Phi_\iota(T_1,\dots,T_4)$. Specialising $T_0=\gamma$ gives the
polynomial $\sum_\iota\gamma^{\iota}\Phi_\iota$ over $\F$, whose coefficients are
$\Qb$-linear combinations $\sum_\iota\gamma^{\iota}c_\iota$; these vanish only if all
$c_\iota=0$, because $\gamma$ is transcendental over $\Qb$. Hence the specialised polynomial
is nonzero over $\F$ and vanishes at $H_\gamma(\pm x),H_\gamma'(\pm x)$. By
\eqref{eq:evenodd}--\eqref{eq:evenoddder} these four numbers are an invertible $\Qb$-linear
image of $G_0(x),G_1(x),(DG_0)(x),(DG_1)(x)$, contradicting their independence over $\F$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:gamma} is the only place where the relative input is used. Without it the
same argument gives the four numbers $H_\gamma(\pm2/3)$, $H_\gamma'(\pm2/3)$ algebraically
independent over $\Qb$, using the classical Subspace Theorem alone.
\end{remark}

\subsection*{Scope}
The derivative assertions are made under \eqref{eq:A}. Theorem~\ref{thm:values} and the
values-only part of Theorem~\ref{thm:dilations} hold for every irrational slope in $(0,1)$.

\subsection*{Reproducibility and AI assistance}
The script \texttt{check\_residue.py} checks finite instances of
Lemmas~\ref{lem:shift}, \ref{lem:project} and~\ref{lem:isolate} in exact arithmetic,
including the necessity of the correction $e_0$ at the index zero and cases with
$\gcd(n,e)>1$; the limiting arguments are given in the proofs above and are not tested
numerically. ChatGPT assisted with the mathematical development, computation and writing.
Claude carried out repeated adversarial checks of the argument over several passes, which
shared context and were therefore not mutually independent, reconstructed the proofs of
Sections~\ref{sec:shift}--\ref{sec:limits} from the statements, verified in exact arithmetic
the identities of Section~\ref{sec:dilations} and of Remarks~\ref{rem:conic}
and~\ref{rem:ordinary} together with the two rational constants $72/25$ and $135108/625$,
confirmed the bibliographic data of the cited items and read the statements used from
\cite{af2,tanuma,flicker} in their primary texts, and prepared this manuscript. The proofs
of the external results quoted in Section~\ref{sec:input} were not checked. These checks are
neither peer review nor formal verification.

\end{document}